\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[margin=1.05in]{geometry}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\lev}{\operatorname{lev}}

\title[A Lean formalization of Sponaugle's formula]{A Lean formalization of Sponaugle's exact formula for sum-free edge-saturated graphs}
\author{Ryosuke Morita}
\address{Independent Researcher}
\email{rmorita.personal@gmail.com}
\urladdr{ORCID: \href{https://orcid.org/0009-0004-1984-8981}{0009-0004-1984-8981}}
\date{January 3, 2027}

\begin{document}

\begin{abstract}
Label the vertices of a finite simple graph with positive integers. The labelling is
sum-free if no vertex label equals the sum of the labels of two or more distinct neighbours
of that vertex, and the labelled graph is edge-saturated if adding any missing edge
destroys this property. OEIS A399668 asks for the minimum number $a(n)$ of edges of such a
graph on $n$ vertices. In November 2026 J.~Sponaugle, using the AI model Fable~5.2, posted an
exact formula for $a(n)$ together with a written proof. We present a proof of this
formula that has been fully verified in Lean~4 with Mathlib. It follows Sponaugle's proof, with
a shorter argument at one step of the lower bound and a different order of the vertices in the
construction. We claim no new value of or bound on $a(n)$.
\end{abstract}

\maketitle

\section{Introduction}

Throughout, a \emph{labelled graph} is a pair $(G,f)$ where $G=(V,E)$ is a finite simple
graph and $f\colon V\to\mathbb{Z}_{>0}$. Labels may repeat. We write $N(v)$ for the set of
neighbours of $v$.

\begin{definition}\label{def:main}
The labelling $f$ is \emph{sum-free} on $G$ if for every vertex $x$ and every set
$S\subseteq N(x)$ with $|S|\ge 2$ we have $\sum_{w\in S}f(w)\ne f(x)$. The labelled graph
$(G,f)$ is \emph{edge-saturated} if for all distinct non-adjacent $u,v\in V$ the labelling
$f$ is not sum-free on $G+uv$.
\end{definition}

The sequence A399668 in the OEIS~\cite{oeis}, contributed by Gordon Hamilton, is
\[
  a(n)=\min\{\,|E(G)| : |V(G)|=n,\ (G,f)\text{ sum-free and edge-saturated for some }f\,\}.
\]
The entry lists $a(1),\dots,a(9)=0,1,2,3,5,7,9,11,13$, which fits $a(n)=2n-5$ for
$4\le n\le 9$. Hamilton announced the problem on the SeqFan mailing list on November 17, 2026.
On the same day Sponaugle~\cite{post} replied, having given the problem to the AI model
Fable~5.2. The reply attached a PDF with a closed form and a written proof, reported that an exhaustive
search agrees with the formula up to $n=71$, and added that ``more rigor is needed''. The same proof is in the
README of Sponaugle's repository~\cite{sponaugle}, committed on December 12, 2026. That README is the text we
followed, and we cite it for Theorem~\ref{thm:main}.

For $r\ge1$ let $\lev(r)$ be the least integer $c\ge0$ with $r+1\le 2^{c+1}+c$.

\begin{theorem}[Sponaugle~\cite{sponaugle}]\label{thm:main}
For every $n\ge0$,
\[
  a(n)=\sum_{r=1}^{n}\lev(r).
\]
If $c$ is the integer with $2^c+c\le n+1\le 2^{c+1}+c$, then
\[
  a(n)=cn-2^{c+1}-\frac{c(c-3)}2+2 .
\]
For $n\ge4$ we have $a(n)=2n-5$ if and only if $n\le9$.
\end{theorem}

The next terms are $a(10)=16$, $a(11)=19$ and $a(12)=22$. Sponaugle's
README also states that $a(n)=n\log_2n-\Theta(n)$. We verify the following explicit
estimates, whose constants we worked out from the closed form.

\begin{corollary}\label{cor:asym}
For $n\ge1$ we have $n\log_2n-5n\le a(n)\le n\log_2n$. In particular $a(n)\sim n\log_2n$.
\end{corollary}

The contribution of this note is the formal verification of Theorem~\ref{thm:main} and
Corollary~\ref{cor:asym} in Lean~4 (Section~\ref{sec:lean}). Before learning of
Sponaugle's post we had proved the weaker statements $a(n)=\Theta(n\log n)$ and
$a(n)>2n-5$ for $n\ge43$; the theorem above supersedes them.

\section{Basic lemmas}

Fix a sum-free edge-saturated labelled graph $(G,f)$ with $n$ vertices. For a vertex $u$ let
$D(u)=\{w\in N(u): f(w)<f(u)\}$ and $d(u)=|D(u)|$.

\begin{lemma}\label{lem:basic}
Let $u\ne v$ be non-adjacent. Then $f(u)\ne f(v)$, and if $f(u)>f(v)$, then $f(u)-f(v)$ is
the sum of the labels of a nonempty subset of $D(u)$.
\end{lemma}

\begin{proof}
By saturation there are a vertex $x$ and a set $T$ of at least two neighbours of $x$ in
$G+uv$ with $\sum_{T}f=f(x)$. Since $f$ is sum-free on $G$, some $y\in T$ is a neighbour of
$x$ only through the new edge, so $\{x,y\}=\{u,v\}$. Put $S=T\setminus\{y\}\ne\emptyset$; then
$f(x)=f(y)+\sum_S f>f(y)$. Hence the labels differ and $x$ is the endpoint with the larger
label. Each $w\in S$ is a neighbour of $x$ in $G$ and satisfies $f(w)\le f(x)-f(y)<f(x)$.
\end{proof}

In particular every label class is a clique. The next two lemmas count labels.

\begin{lemma}\label{lem:labels}
Let $A\subseteq V$ and $d(u)\le t$ for all $u\in A$. Then at most $2^t+t$ different labels
occur on $A$.
\end{lemma}

\begin{proof}
Let $u\in A$ have the largest label on $A$. A label $\ell<f(u)$ that occurs in $G$ either
occurs on $D(u)$, or is carried by a vertex not adjacent to $u$; in the second case $f(u)-\ell$
is one of at most $2^{d(u)}-1$ nonempty subset sums by Lemma~\ref{lem:basic}. So at most
$t+2^t-1$ labels are smaller than $f(u)$. \end{proof}

\begin{lemma}\label{lem:repeated}
Let $A\subseteq V$ and $d(u)\le t$ for all $u\in A$, and suppose that the label of each
vertex of $A$ occurs at least twice in $G$. Then at most $2^t$ different labels occur on $A$.
\end{lemma}

\begin{proof}
We may assume $A\ne\emptyset$. Let $u\in A$ have the largest label on $A$ and write $D=D(u)$.
Let $K$ be the set of labels that occur at least twice on $D$, and for $\ell\in K$ choose
different $a_\ell,b_\ell\in D$ with label $\ell$. Consider a label $\ell$ on $A$ that is not
in $K$. We claim that $\ell=f(u)-\sum_{w\in S}f(w)$ for some $S\subseteq D$. For $\ell=f(u)$ take
$S=\emptyset$. If $\ell<f(u)$, then $\ell$ occurs at least twice in $G$ but not twice on $D$,
so some vertex with label $\ell$ lies outside $D$. It is not adjacent to $u$, and
Lemma~\ref{lem:basic} gives $S$.

If $S=\{b_m\}$ for some $m\in K$, we can replace it by $\{a_m\}$, which has the same sum. The
set $\{a_m\}$ is not of the form $\{b_{m'}\}$, because $m'\ne m$ would give a different label.
So the labels outside $K$ come from at most $2^{|D|}-|K|$ sets $S$, and the total number of
labels is at most $|K|+2^{|D|}-|K|\le2^t$. \end{proof}

\section{Lower bound}

Order the vertices by label, with ties broken in a fixed way. For a vertex $u$ let $e(u)$ be the
number of earlier vertices with the same label, and $b(u)=d(u)+e(u)$. As label classes are
cliques, $b(u)$ is the number of neighbours of $u$ that come before $u$, so
$|E|=\sum_u b(u)$.

\begin{lemma}\label{lem:count}
For every $c\ge0$, at most $2^{c+1}+c-1$ vertices satisfy $b(u)\le c$.
\end{lemma}

\begin{proof}
For $0\le i\le c$ let $A_i$ be the set of vertices with $b(u)\le c$ and $e(u)=i$. Vertices of
$A_i$ have different labels and satisfy $d(u)\le c-i$. By Lemma~\ref{lem:labels},
$|A_0|\le 2^c+c$. If $i\ge1$, the labels on $A_i$ occur at least twice, so
$|A_i|\le 2^{c-i}$ by Lemma~\ref{lem:repeated}. The sum is
$2^c+c+(2^{c-1}+\dots+1)=2^{c+1}+c-1$. \end{proof}

By definition $\lev(r)>c$ holds exactly when $r>2^{c+1}+c-1$. Lemma~\ref{lem:count} therefore
gives $|\{u:b(u)>c\}|\ge|\{r\le n:\lev(r)>c\}|$ for every $c$, and summing over $c\ge0$ yields
\begin{equation}\label{eq:lower}
  |E|=\sum_u b(u)\ \ge\ \sum_{r=1}^n\lev(r).
\end{equation}

\section{The construction}

Consider the infinite sequence of labels, arranged in levels,
\[
  1\ \big|\ 2,\,1,\,3\ \big|\ 4,\,1,\,3,\,5,\,7\ \big|\ 8,\,1,\,3,\,5,\dots,15\ \big|\ \cdots
\]
Level $0$ consists of one vertex $o$ with label $1$. For $c\ge1$, level $c$ consists of a vertex
with label $2^c$ followed by $2^c$ vertices with the labels $1,3,\dots,2^{c+1}-1$. The $r$-th
vertex has level $\lev(r)$. This is the graph of~\cite{sponaugle}, except that there the vertex
$2^c$ stands after the labels $1,3,\dots,2^c-1$ of its level. The first $n$ vertices can therefore form a
different graph here, and the edge count below is adapted to our order. Join two vertices if
\begin{enumerate}
\item both labels are powers of two greater than $1$; or
\item their labels are equal and odd; or
\item one label is a power $2^j$ with $j\ge1$ and the other is an odd number greater than $2^j$; or
\item one of them is $o$ and the other has label $2^j$ with $j\ge1$.
\end{enumerate}
Let $G_n$ be the induced graph on the first $n$ vertices.

\emph{Sum-free.} All labels in a forbidden sum at $x$ are smaller than the label of $x$. The
smaller neighbours of an odd vertex have even labels. The smaller neighbours of the vertex
$2^c$ have the different labels $1,2,\dots,2^{c-1}$ with total at most $2^c-1$.

\emph{Saturated.} Let $u,v$ be non-adjacent. Their labels differ, say $f(u)>f(v)$; then $f(v)$ is
odd, and $v\ne o$ if $f(u)$ is even. It suffices to find a nonempty set $S$ of neighbours of
$u$ with $v\notin S$ and $\sum_Sf=f(u)-f(v)$. Write $f(u)-f(v)$ as a sum of different powers of
two. If $f(u)$ is odd, then $1$ is not used and each power $2^j$ that is used is less than
$f(u)$; the vertices with labels $2^j$ are neighbours of $u$, and come before $u$. If
$f(u)=2^c$, all powers used are less than $2^c$, and we take the vertices with these labels
for $2^j$ with $j\ge1$ and the vertex $o$ for $1$. They come before $u$, so they
belong to $G_n$.

\emph{Edge count.} We show that the vertex $u$ of level $c$ has at most $c$ neighbours that are
earlier in the order by label, ties broken by position. If $f(u)=2^c$, these are among $o$ and
the vertices $2,4,\dots,2^{c-1}$. If $f(u)=2m+1$ is odd, with $m<2^c$, these are the vertices
$2^j$ with $j\ge1$ and $2^j<2m+1$, and earlier vertices with the same label. Let $h$ be the number
of the former. The label $2m+1$ occurs only in levels $\ge h$, because level $i$ contains odd
labels up to $2^{i+1}-1$ only. So the same label occurs in at most $c-h$ earlier levels, once
in each, and the total is at most $c$. Hence $G_n$ has at most $\sum_{r\le n}\lev(r)$ edges, and
with \eqref{eq:lower} this proves the first formula of Theorem~\ref{thm:main}.

\section{Closed form and growth}

The closed form follows by induction on $n$. For $n=0$ we have $c=0$ and both sides are $0$. If $n+2\le 2^{c+1}+c$ the right-hand side
increases by $c=\lev(n+1)$, and at $n+2=2^{c+1}+c+1$, where $c$ is replaced by $c+1$, it increases
by $c+1=\lev(n+1)$. For the last claim, the closed form with $c=1$ and $c=2$ gives $a(4)=3$ and
$a(n)=2n-5$ for $5\le n\le9$, while $a(10)=16>15$ and $\lev(r)\ge2$ for $r\ge5$, so
$a(n)>2n-5$ for $n\ge10$.

For Corollary~\ref{cor:asym} let $n\ge1$ and let $c$ be as in Theorem~\ref{thm:main}. Then
$2^c\le n\le2^{c+2}$, so $c\le\log_2n\le c+2$. The closed form gives $a(n)\le cn$, because
$2^{c+1}+\frac{c(c-3)}2\ge2$, and also $2a(n)\ge 2cn-6n$, because $c^2\le 2^{c+1}+3c$ and $2^c\le n$. Hence
$a(n)\ge cn-3n\ge n\log_2n-5n$.

\section{Formal verification}\label{sec:lean}

Theorem~\ref{thm:main} and Corollary~\ref{cor:asym} are proved in Lean~4 (v4.37.1) with Mathlib, without \texttt{sorry} and
using only the standard axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. The statement file defines \texttt{SumFree} and \texttt{Saturated} as in
Definition~\ref{def:main}, with labels in $\mathbb{N}$ and an explicit positivity hypothesis,
defines \texttt{minEdges n} as the least number of edges over all admissible graphs on
\texttt{Fin n}, and states
\begin{center}
\begin{tabular}{ll}
\toprule
Lean name (namespace \texttt{A399668}) & statement\\
\midrule
\texttt{edgeCounts\_nonempty} & admissible graphs exist for every $n$\\
\texttt{minEdges\_eq\_sum} & Theorem~\ref{thm:main}, sum formula\\
\texttt{closed\_form} & Theorem~\ref{thm:main}, closed form\\
\texttt{minEdges\_eq\_iff} & Theorem~\ref{thm:main}, $a(n)=2n-5\iff n\le9$ for $n\ge4$\\
\texttt{minEdges\_bounds} & Corollary~\ref{cor:asym}, bounds\\
\texttt{tendsto\_minEdges} & Corollary~\ref{cor:asym}, $a(n)/(n\log_2n)\to1$\\
\bottomrule
\end{tabular}
\end{center}
\begin{sloppypar}
Comparator, with the Lean kernel and the independent kernels con-ron and NanoDa, accepts the
proofs against the statements. The development is available at
\url{https://github.com/rmorita-research/sum-free-saturated-graphs}, and its commit \texttt{ebc496d}
is registered in the Palomar registry as
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2027-01-02-000083&version=1}{PALOMAR-2027-01-02-000083},
version~1~\cite{palomar}. Registration is not peer review. The repository also contains an earlier
version of this note.
\end{sloppypar}

The formula, the infinite graph and the strategy of the lower bound are
Sponaugle's~\cite{sponaugle}. The way of counting subset sums in the proof of
Lemma~\ref{lem:repeated}, the order inside the levels with the edge count adapted to it,
and the constants in Corollary~\ref{cor:asym} are ours. We searched the OEIS, SeqFan, the
Palomar registry, Hexagon, GitHub and the web on December 31, 2026 and found no earlier Lean
proof of the formula; such a search cannot rule one out.

\section*{Methodology and use of AI}
The proofs written here, the Lean formalisation and the text of this note were produced by an AI
agent (Claude Opus~5.5 and Claude Opus~5.6, running in Claude Code) at the request of the author.
The author chose the topic and decided to formalise Sponaugle's result, but does not claim to
understand the proof and did not read the Lean code. AI reviews by Claude Fable~5.2 (before version~1, and of the
changes in version~2) and by Claude Opus~5.6 (of version~1) checked the note, the formal statements and the sources, and their corrections were
applied; Claude Opus~5.6 is also one of the models that produced the work. No human has checked the
written proofs or the Lean code. Every statement of Theorem~\ref{thm:main} and Corollary~\ref{cor:asym} is checked by the
Lean formalisation.

\end{document}